\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={When causal attention costs only a logarithm},
pdfsubject={Pathwise regret with stable input frequencies}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\T}{\mathsf T}

\newcommand{\ang}[1]{\langle #1\rangle}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries When causal attention costs only a logarithm\par}
\vspace{.55em}
{\large Constant-state prediction against smooth history-dependent networks\par}
\vspace{.5em}
{\small 1 January 2027}
\par\medskip{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}
\end{center}
\begin{abstract}
An online learner observes a state from a fixed finite alphabet, predicts a label, and sees the answer. Its competitor may reread the entire state history using a smooth residual network of arbitrary finite width and depth. For bounded total step size and uniform regularity, we construct a predictor whose excess log loss on every sequence is at most a constant times $\log(2n)+\inf_\rho\sum_{t\le n}\|q_t-\rho\|^2$, where $q_t$ is the empirical distribution of input states through time $t$. The predictor needs a constant number of real registers and operations per step. A second implementation uses $O(\log n)$ working bits. For exogenous finite Markov input with a single closed class the regret is $O(\log n)$ in expectation and $O(\log(2n)+\log(1/\alpha))$ with probability $1-\alpha$, simultaneously for all horizons and all label sequences. A constant subfamily gives a matching logarithmic lower bound. The proof separates a direct response to the current empirical distribution from an average of perturbations to past states. The latter has a simple kernel, $1/\max(s,t)$. The same kernel admits an independent proof by sequential betting. Despite the logarithmic learning cost, two uniform attention layers can beat every mixture of bounded single-layer readers by $\Theta(\sqrt n)$ nats even on inputs with bounded total squared frequency error.
\end{abstract}

\section{A distinction between two kinds of history}
The entire past of a sequence is a rich object even when it consists of just two symbols. Can a learner with fixed state compete with a network that has unrestricted access to that past? Without specifying how the past enters the model, even a finite input alphabet gives little guidance.

We study causal averaging networks, including a class of position-free softmax attention networks. The labels can depend arbitrarily on the inputs. The network may be chosen after seeing the entire sequence. At time $t$ the distribution $q_t$ of the first $t$ inputs is immediately available. The distribution of hidden vectors at the preceding layer is generally inaccessible. Our main result gives a precise sense in which that difference can cost very little.

The first effect of the input counts is a linear function of $q_t$. The first effect of moving the old hidden vectors is an average of another, unknown sequence. We show that the sum of squares of this sequence and the absolute sum of the remaining errors are both bounded by the variation of $q_t$ around a constant in squared error. The unknown sequence may have one free vector per step. The cost of competing with its averages is only logarithmic plus the sum of squares of the vectors. This is where the use of history matters.

Earlier work in this project \cite{word,pass} gives a cubic logarithm on every single word, where a label must become the next input. It also gives a cubic logarithm for a separate stream of inputs satisfying a suitable balance condition. The logarithm here is sharp on a more restricted set of input paths. It does not apply to every word. The new reduction uses a real first-order expansion with a quadratic remainder. This avoids searching for a feedback rule or constructing analytic transition curves.

\section{The protocol and the result}\label{sec:main}
Let $s_t\in[d]$, $y_t\in[m]$, $m\ge2$. The learner observes $s_t$ before predicting $y_t$. It then observes $y_t$. A reader $f$ outputs $p_t^f$ from $s_{1:t}$ alone. For a forecaster $p$ that may also use past labels write
\[
 \mathcal R_n(p)=\sup_f \sum_{t=1}^n\log\frac{p_t^f(y_t)}{p_t(y_t)},\qquad
 q_t(c)=\frac1t\sum_{i\le t}\ind_{\{s_i=c\}}.
\]
Use natural logarithms. Define
\begin{equation}\label{eq:energy}
 \mathcal E_n(\rho)=\sum_{t=1}^n\nm{q_t-\rho}_2^2,\qquad
 \mathcal E_n^*=\min_{\rho\in\Delta_d}\mathcal E_n(\rho).
\end{equation}
Here $\Delta_d$ denotes the probability simplex on $d$ symbols. The minimizing $\rho$ is the average of the $q_t$, generally different from $q_n$. The learner is given neither $\rho$ nor $n$.

\smallhead{Readers.}
The initial state of a reader is $z_t^0=e_{s_t}$, a learned lookup. Suppressing layer indices write
\begin{equation}\label{eq:network}
 z_t^+=z_t+h\,\Phi\left(z_t,\frac1t\sum_{i\le t}K(z_t,z_i)\right),
 \qquad h\ge0,\qquad\sum h\le T .
\end{equation}
A final map $L$ returns $m-1$ logits relative to the last outcome. Append zero and apply softmax. The layers may have different maps. Within a network the residual state dimension is fixed. Depth, state dimension and kernel output dimensions can be arbitrarily large finite numbers.

Use sup norms for hidden and kernel spaces and the corresponding induced norms for derivatives. Fix $T$ and common bounds as follows. Assume the lookups and increments $\Phi$ are bounded with trajectories in a common bounded state box, including the constant-distribution trajectories defined below. On the box, $K$ is bounded and Lipschitz in both arguments. Its derivative in the \emph{first} argument exists, is bounded and is Lipschitz jointly in both. Assume $\Phi$ and $L$ are bounded with bounded Lipschitz first derivatives on convex domains containing the required states and kernel averages, with the query and source boxes large enough for all line segments used below. All these bounds are uniform. Derivatives of $K$ in its source argument are unnecessary.

\smallhead{Softmax attention.}
Set $K(z,v)=\exp(z^\T Qv)(1,Dv)$, and for the scalar-vector pair $(a,b)$ use
\[
 \Phi(z,(a,b))=\tanh(Bz+C b/a+b_0).
\]
This satisfies the assumptions when lookup and bias coordinates, the absolute entry sum of $Q$, and the maximum absolute row sums of the other linear maps are uniformly bounded. Indeed states stay within the initial bound plus $T$, and the averaged denominator stays uniformly positive. Concatenating multiple kernels works under the same uniform map bounds. No unbounded positional scores, local attention mask or normalization singularity is covered.

\begin{theorem}[A pathwise upper bound]\label{th:main}
For fixed alphabets and regularity bounds a sequential predictor independent of the horizon satisfies, for every input and label sequence,
\begin{equation}\label{eq:th}
 \mathcal R_n(p)\le C\big(\log(2n)+\mathcal E_n^*\big).
\end{equation}
It uses $O(1)$ real registers and $O(1)$ real operations per step, counting exponentials as elementary. There is a rational predictor satisfying the same bound with $O(\log(2n))$ working bits and polynomial logarithmic bit time per step.
\end{theorem}

\begin{theorem}[Sharp order on Markov inputs]\label{th:mc}
Suppose the states follow an exogenous finite time-homogeneous Markov chain with one closed communicating class, from any initial distribution. For each $0<\alpha<1$, with probability at least $1-\alpha$, simultaneously for all horizons and every sequence of labels,
\[
 \mathcal R_n(p)\le C'\big(\log(2n)+\log(1/\alpha)\big).
\]
Here $C'$ may depend on the chain. The learner is not told its transition law. Expected worst-label regret is $O(\log(2n))$. For any fixed input path, whenever the class contains a nondegenerate interval of constant binary probabilities or its categorical embedding, every predictor incurs $\Omega(\log n)$ regret on some labels.
\end{theorem}

For example, deterministic paths with $\nm{q_t-\rho}=O(t^{-1/2})$ have the sharp order. The Markov result cannot be obtained by assuming that exact pointwise bound holds with a finite random constant. It is the accumulated squared deviations that matter. Even zero-entropy periodic inputs are allowed. On the other hand, a sequence with two long regimes can have $\mathcal E_n^*$ of order $n$. Our guarantee is then uninformative.
\section{A reduction for the whole network}\label{sec:decomp}
Let $H$ be the prefix averaging matrix on $n$ rows,
\[
 H_{ti}=t^{-1}\ind_{\{i\le t\}},\qquad
 (H b)_t=t^{-1}\sum_{i\le t} b_i .
\]
We use $\nm{H b}_{\ell^2}\le C_H\nm{b}_{\ell^2}$ even for sequences in a normed space, where $\ell^2$ denotes the Euclidean norm of the list of individual norms. It suffices to apply the scalar bound to that list. For a short proof, take weights $w_i=i^{-1/2}$. Then $\sum_i H_{ti}w_i\le2w_t$ and $\sum_t H_{ti} w_t\le 3 w_i$. Cauchy--Schwarz with weights and summation give $C_H=\sqrt6$, sufficient here.

Let $l_{t,s}$ denote the reader's logits at a hypothetical query started at $e_s$, retaining the actual source vectors including row $t$ at every layer. At $s=s_t$ this gives the actual logits. Use $\|\cdot\|$ for the sup norm on arrays, including the maximum over hypothetical states, and absorb all conversions on fixed input and output spaces into constants.

\begin{lemma}[Direct and averaged responses]\label{lem:reduce}
For any $\rho\in\Delta_d$ and any reader, there are matrices $W_s$ and arrays $b_i,r_t$ indexed by state and relative logit such that
\begin{equation}\label{eq:decomp}
 l_{t,s}=W_s(1,q_t)^\T+(Hb)_{t,s}+r_{t,s},
\end{equation}
where $(1,q_t)^\T$ denotes the column of the intercept and the $d$ frequencies. Uniformly in all dimensions of the reader and in $n$,
\begin{align}
 \max_s\nm{W_s}_{\rm F}+\max_i\nm{b_i}&\le C, \label{eq:bounded}\\
 \sum_{i\le n}\nm{b_i}^2+\sum_{t\le n}\nm{r_t}&\le C\,\mathcal E_n(\rho).\label{eq:residual}
\end{align}
\end{lemma}

The distinction between the two norms in \eqref{eq:residual} is important. An $\ell^2$ bound on the error of a static logit approximation alone can leave a loss gap of order $\sqrt{n\mathcal E_n(\rho)}$ on adversarial labels.

\begin{proof}
Define homogeneous states by $\bar z_s^0=e_s$ and
\[
 \bar J_s=\sum_c \rho_c K(\bar z_s,\bar z_c),\qquad
 \bar z_s^+=\bar z_s+h\Phi(\bar z_s,\bar J_s).
\]
At the input of one layer let $z_{t,s}$ be the hypothetical actual-history states and put
\[
 u_{t,s}=z_{t,s}-\bar z_s,\quad e_t=\max_s\nm{u_{t,s}},\quad
 x_t=q_t-\rho,\quad a_t=\nm{x_t}_2.
\]
The array $e$ changes with the layer. Write $J_{t,s}=t^{-1}\sum_{i\le t}K(z_{t,s},z_{i,s_i})$. Lipschitz bounds yield
\[
 \max_s\nm{J_{t,s}-\bar J_s}\le C(e_t+a_t+(He)_t).
\]
Thus $e_t^+\le e_t+Ch(e_t+a_t+(He)_t)$, whence
\[
 \nm{e^+}_{\ell^2}\le(1+C h)\nm e_{\ell^2}+C h\nm a_{\ell^2}.
\]
Starting at zero, iteration gives $\nm e_{\ell^2}\le C_T\nm a_{\ell^2}$ at every layer. There is also a uniform sup bound by the state box.

\smallhead{Keep source motion inside its average.}
Use the following objects for each $s$ at the present layer,
\begin{align*}
 F_s x&=\sum_c x_c K(\bar z_s,\bar z_c),&
 D_s&=\sum_c \rho_c\,\partial_1 K(\bar z_s,\bar z_c),\\
 b^K_{i,s}&=K(\bar z_s,z_{i,s_i})-K(\bar z_s,\bar z_{s_i}).
\end{align*}
The source term is exact, and $\nm{b^K_i}\le C e_i$. Expanding only the current query gives
\begin{equation}\label{eq:query}
 J_{t,s}-\bar J_s=F_s x_t+D_s u_{t,s}+(H b^K)_{t,s}+\epsilon_{t,s},
 \quad
 \nm{\epsilon_t}\le C e_t(e_t+a_t+(He)_t).
\end{equation}
Indeed at the fixed query $\bar z_s$ the first and third terms give exactly the difference of averages. The derivative averaged over actual sources differs from $D_s$ by at most $C(a_t+(He)_t)$ and the query Taylor error is $O(e_t^2)$. Therefore $\sum_t\nm{\epsilon_t}\le C_T\nm a_{\ell^2}^2$. Expanding the sources separately and summing absolute remainders after averaging could have introduced a spurious logarithm.

\smallhead{Close the representation under depth.}
Apply the first-order expansion of $\Phi$ at $(\bar z_s,\bar J_s)$. All derivatives there are time independent. By \eqref{eq:query} the recurrence has the form
\[
 u_{t,s}^+=(I+h A_s)u_{t,s}+
 h B_s x_t+h C_s(Hb^K)_{t,s}+h\,\epsilon'_{t,s},
\]
where $A_s,B_s,C_s$ have uniformly bounded operator norms and
$\nm{\epsilon'_t}\le C(e_t+a_t+(He)_t)^2$. Start with zero coefficients in $u_{t,s}=V_s x_t+(H b^z)_{t,s}+r^z_{t,s}$. Each $I+h A_s$ commutes with time averaging. The new coefficients are obtained by applying this map and adding $hB_s$, $hC_s b^K_{i,s}$ and $h\epsilon'_{t,s}$ to the three respective arrays. In particular
\begin{align*}
 \nm{V^+}&\le(1+Ch)\nm V+Ch,\\
 \nm{(b^z)^+}_{\ell^2}&\le(1+Ch)\nm{b^z}_{\ell^2}+C_T h\nm a_{\ell^2},\\
 \nm{(r^z)^+}_{\ell^1}&\le(1+Ch)\nm{r^z}_{\ell^1}+C_T h\nm a_{\ell^2}^2 .
\end{align*}
The sup bound for $b^z$ follows from the same recursion and the uniform bound on $b^K$. Iteration uses only $\sum h\le T$. Expand $L$ once at the final homogeneous state. Its additional remainder is bounded by $Ce_t^2$. Absorb the homogeneous logits and the shift by $-\rho$ in the intercept. This proves the lemma.
\end{proof}
\section{An expanding regression in fixed space}\label{sec:kernel}
We first prove the real-arithmetic part of Theorem~\ref{th:main}. Use one independent learner for each current state $s$, with the same global clock. For analysis at horizon $n$ take features
\[
 v_t=(1,q_t,\underbrace{1/t,\ldots,1/t}_{t},0,\ldots,0)^\T\in\R^{1+d+n}.
\]
The final $n$ coordinates form the $t$th row of $H$. Their Gram kernel is
\begin{equation}\label{eq:gram}
 (HH^\T)_{t i}=\frac{\min(t,i)}{ti}=\frac1{\max(t,i)}.
\end{equation}
Their squared lengths add up to $\sum_{t\le n}1/t$. Regard the matrices obtained by appending the columns $b_{1,s},\ldots,b_{n,s}$ to $W_s$ as fixed competitors $C_{*,s}$. Lemma~\ref{lem:reduce} yields
\[
 \sum_s\nm{C_{*,s}}_{\rm F}^2\le C(1+\mathcal E_n(\rho)).
\]
Their outputs on every row are bounded by a fixed $R$ by \eqref{eq:bounded}. Choose an integer $R$ this large throughout. No bound on their Frobenius norm is required in advance.

\subsection{The projected update}
Here is the online Newton calculation used in both algorithms. For the active state suppress the indices. Let $A$ start at identity, $C$ at zero. For feature $v$, put
\begin{align}
 w=A^{-1}v,\quad h_0=v^\T w,\quad
 z&=\operatorname{clip}_{[-R,R]}(Cv),&
 C^c&=C+(z-Cv)w^\T/h_0,\label{eq:clip}\\
 p&=\operatorname{softmax}(z,0),&
 A^+&=A+\gamma vv^\T.\nonumber
\end{align}
After observing $y$ set $g=(p_j-\ind_{\{j=y\}})_{j<m}$ and
\[
 C^+=C^c-g w^\T/(1+\gamma h_0).
\]
Choose $0<\gamma\le e^{-4R}/(2m^2)$. The row constraint projection follows \cite{luo}. The feature contains an intercept, so $h_0>0$.

\begin{lemma}[Online comparison]\label{lem:ons}
For any fixed competitor $C_*$ with outputs in the box, write $\ell_y(z)$ for log loss with last logit zero. On the visits to one state,
\[
 \sum_t (\ell_{y_t}(z_t)-\ell_{y_t}(C_*v_t))
 \le \tfrac12\nm{C_*}_{\rm F}^2+\gamma^{-1}\log\det A_{\rm end}
 -\tfrac{\gamma}{2}\sum_t\nm{z_t-C_*v_t}_2^2.
\]
\end{lemma}
\begin{proof}
The Hessian is a categorical covariance on $m-1$ coordinates. Extend a test vector by a zero last component. For binary labels the scalar Hessian is at least $e^{-R}/(1+e^{-R})^2$ on the box, so one may take half that value for $\gamma$ in this lemma. In the general case the variance formula includes all pairs with the last component and each probability is at least $e^{-2R}/m$, giving Hessian at least $2\gamma I$. Define $\nm{D}_A^2=\tr(DAD^\T)$. For any desired output shift $a$, $a w^\T/h_0$ has least squared $A$-norm, equal to $\nm a_2^2/h_0$. Thus the clipped update is a metric projection and cannot increase distance to $C_*$. Expand the next squared distance, using $(A^+)^{-1}v=w/(1+\gamma h_0)$. With $z_*=C_*v$ this gives
\begin{align*}
 2(\ell_y(z)-\ell_y(z_*))&\le2g^\T(z-z_*)-2\gamma\nm{z-z_*}_2^2\\
 &\le \nm{C-C_*}_A^2-\nm{C^+-C_*}_{A^+}^2
 +\nm g_2^2\frac{h_0}{1+\gamma h_0}
 -\gamma\nm{z-z_*}_2^2 .
\end{align*}
Now $\nm g_2^2\le2$ and $\gamma h_0/(1+\gamma h_0)\le\log(1+\gamma h_0)$. Sum and apply the determinant lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} in real arithmetic]
In each state's final metric, partition the original features and the averaging features. The determinant is at most the product of the two principal determinants by a Schur complement. The first has log determinant at most $(d+1)\log(1+2\gamma n)$. In the second use $\log\det(I+M)\le\tr M$ for positive semidefinite $M$. Its contribution is at most $\gamma\sum_{t\le n}1/t$. Lemma~\ref{lem:ons} therefore gives $O(\log(2n)+\mathcal E_n(\rho))$ regret against the expanded matrices. The absolute logit remainder in Lemma~\ref{lem:reduce} costs at most $2\sum_t\nm{r_t}$ by the log-loss gradient bound in $\ell^1$. This comparison holds on the realized path whichever $\rho$ and reader are used. Take the supremum over readers and the minimum over $\rho$.

To implement the expansion let $P_t$ be the matrix whose columns are the first $d+1$ coordinate vectors followed by the unscaled indicator of the first $t$ time coordinates. Store just $D=C P_t$ and $J=P_t^\T A^{-1}P_t$ in every state. Write $x=(1,q_t,1/t)^\T$ and $e$ for its last coordinate vector. At $t=1$ initialize $D=0$, $J=I$. At each $t>1$ add $ee^\T$ to $J$ in \emph{every} state and leave $D$ unchanged before processing the row. Indeed the newly included coordinate has never occurred before and is an untouched identity direction. Since $v_t=P_t x$, in the current state let $w=Jx$, $h_0=x^\T w$, $z=\operatorname{clip}_{[-R,R]}(Dx)$. Forecast as before. Upon receiving the answer put
\begin{align}
 D^+&=D+(z-Dx)w^\T/h_0-gw^\T/(1+\gamma h_0),\nonumber\\
 J^+&=J-\gamma ww^\T/(1+\gamma h_0).\label{eq:compressed}
\end{align}
These identities follow by multiplying the expanded updates by $P_t$ and applying the rank-one inverse formula. The calculation is independent of $n$. The matrices have $d+2$ columns, and exact running counts compute $q_t$. For fixed $d,m$ all costs per step and the number of registers are bounded.
\end{proof}

This use of a time kernel is related to kernel online learning and dynamic-to-static regret reductions \cite{cal,jac}. The kernel is also Brownian covariance sampled at reciprocal times. Compression is a recursive least-squares calculation with variance added in one direction, closely related to second-order tracking methods \cite{mor}. The reduction to this particular regression problem is the part that uses the reader class.
\section{A second algorithm from the same kernel}\label{sec:bet}
A different construction gives the bit bound with elementary rounding. It also explains what information a useful correction needs. Run \eqref{eq:clip} on just $(1,q_t)^\T$ in each state, omitting all time coordinates, and call the resulting predictions $u_t$. Form the joint residual vector, with a block for every state and a coordinate for every outcome, including the last,
\[
 d_t^{sj}(u;y)=\ind_{\{s_t=s\}}\big(\ind_{\{y=j\}}-u_t(j)\big),\qquad
 S_t=\sum_{i\le t}d_i(u;y_i),\quad S_0=0 .
\]
With $\beta=1/16$ the actual forecast is
\begin{equation}\label{eq:self}
 p_t(y)=u_t(y)\left(1+\frac{\beta}{t}\ang{S_{t-1},d_t(u;y)}\right).
\end{equation}
The factor has conditional average one under $u_t$. Its displacement from one is at most $2\beta$ since $\nm{d_t}_2\le\sqrt2$. Updates always use the base predictions $u_t$. The formula uses the vector past-average strategy of Kumon and Takemura \cite{kumon}. With their first move zero, subsequent moves $d_t/\sqrt2$ and operator $2\beta I$, the strategy gives exactly these factors. We give the log calculation to explain why this old strategy addresses the history term of \eqref{eq:decomp}.

\begin{lemma}\label{lem:pay}
Let $d$ stack the actual base residuals by time, with $H$ acting on the time index of each coordinate. Then the cumulative gain satisfies
\[
 \sum_{t\le n}\log\frac{p_t(y_t)}{u_t(y_t)}
 \ge (\beta/2-2\beta^2)\nm{H^\T d}_2^2-\beta\sum_{t\le n}1/t .
\]
\end{lemma}
\begin{proof}
The kernel identity \eqref{eq:gram} and telescoping squares give
\begin{align}
 \nm{H^\T d}_2^2
 &=2\sum_{t=1}^n\ang{S_{t-1},d_t}/t+\sum_{t=1}^n\nm{d_t}_2^2/t
 \label{eq:dual}\\
 &=\nm{S_n}_2^2/n+\sum_{t<n}\nm{S_t}_2^2/(t(t+1)).\nonumber
\end{align}
Expand $\log(1+x)\ge x-x^2$ for $|x|\le1/2$. The first line controls the linear term and the second bounds $\sum_t\nm{S_{t-1}}_2^2/t^2$ by $\nm{H^\T d}_2^2$. Apply Cauchy--Schwarz and $\nm{d_t}_2^2\le2$.
\end{proof}

\begin{proof}[Direct comparison for \eqref{eq:self}]
Let $a_t=W_{s_t}(1,q_t)^\T$ and $g_t=\operatorname{softmax}(a_t,0)$. Apply Lemma~\ref{lem:ons} to the short features and retain the last term. The Lipschitz property of softmax gives, with $M=\sum_t\nm{u_t-g_t}_2^2$,
\[
 \sum_t\log(g_t(y_t)/u_t(y_t))\le C\log(2n)-cM .
\]
By concavity of log probability at $a_t$ and Lemma~\ref{lem:reduce},
\[
 \sum_t\log(p_t^f(y_t)/g_t(y_t))
 \le \ang{Hb,d(g)}+2\sum_t\nm{r_t}.
\]
Here append zero in the last output coordinate of $b$ for each state. Replace $d(g)$ by $d(u)$ at cost at most $\nm{Hb}_2\sqrt M\le cM/2+C'\nm b_2^2$ by the norm bound on $H$. The remaining term is exactly $\ang{b,H^\T d(u)}$. For any $\xi>0$ this is at most $\xi\nm{H^\T d(u)}_2^2+\nm b_2^2/(4\xi)$. Choose $\xi=\beta/2-2\beta^2$ and subtract the gain in Lemma~\ref{lem:pay}. Using \eqref{eq:residual} finishes the comparison.
\end{proof}

The two proofs use the same operator on opposite sides of the inner product. One represents each possible averaged perturbation. The other earns log likelihood from a residual statistic that upper bounds the effect of every such perturbation simultaneously.

\section{Logarithmic working bits}\label{sec:bits}
Here we specify a bit implementation of \eqref{eq:self}. This avoids storing a rational inverse accumulated over many different denominators. All dimensions and envelope parameters are fixed. Choose dyadic $\gamma$ and nested dyadic grids of mesh
\[
 \eta_t=2^{-a-10\lceil\log_2(2t)\rceil}
\]
with a sufficiently large fixed integer $a$. Approximate the frequencies for the short features on the current grid, keeping the intercept exactly one. Running integer counts still give the true frequencies. The comparator output changes by $O(\eta_t)$ and remains inside the box after adding one unit of slack to $R$ at the outset. The comparison \eqref{eq:decomp} then has an extra summable logit error.

Store $A$ exactly for the rounded features. All entries have denominator dividing the denominator of $\gamma$ times $\eta_t^{-2}$ and magnitude $O(t)$. Since the dimension is constant, the exact solve for $w$ and the projection in \eqref{eq:clip} use rationals of $O(\log(2t))$ bits given coefficients of that size. The intercept keeps $h_0$ positive. Store $C$ rounded to the current grid after every update.

Compute a probability vector $\widetilde u_t$ on the grid within $C_m\eta_t$ of the softmax of the projected logits. Fixed-radius exponentials can be evaluated by the Taylor recurrence through $O_R(\log(2t))$ terms, rounding intermediate terms on a finer grid. When a term is multiplied by $z/j$, any local additive error propagates over $k$ more terms by at most $R^k/k!$. Thus each local rounding contributes at most $e^R$ times its size to the final sum. A mesh at most a sufficiently small fixed multiple of $\eta_t^2$ suffices. Intermediate additions, multiplications and division by the integer index take $O(\log(2t))$ bits. Normalize and round the first $m-1$ coordinates, assigning the last the balance. The fixed softmax floor permits all probabilities to stay positive. Use this computed vector consistently for the gradient, the residual sums and \eqref{eq:self}.

We justify accumulated errors without assuming the computed path stays close to an ideal trajectory. Given the stored coefficients, a single step differs from the exact update from that point by $O(\eta_t\sqrt{t})$ in $A^+$ norm. Indeed the gradient error contributes $O(\eta_t/\sqrt\gamma)$ by the leverage bound, and the final grid rounding is multiplied by at most $\sqrt{\nm{A^+}_{\rm op}}=O(\sqrt t)$. Before the displacements the projection decreases distance to zero in $A$ norm. Changing to $A^+$ increases squared norm by at most $\gamma(m-1)R^2$ at the projected coefficients. The exact gradient displacement is bounded by $\sqrt{2/\gamma}$ in $A^+$ norm. Induction now bounds the stored norm by $O(t)$, so each coefficient uses $O(\log(2t))$ bits. The one-step change in squared distance to the bounded competitor caused by rounding is $O(t^{3/2}\eta_t)$, summable. The loss and squared probability discrepancies at the computed logits change by $O(\eta_t)$ using the common probability floor. Thus the short-feature inequality with the negative $cM$ term holds with the computed probabilities up to a bounded additive cost.

Finally the cumulative $S_t$ is on the current grid by nesting, has magnitude $O(t)$ and can be used in the exact rational correction without storing a product of likelihoods. Lemma~\ref{lem:pay} applies literally to these computed forecasts. This proves the remaining assertion of Theorem~\ref{th:main} with $O(\log(2n))$ bits of total working space, including temporary arithmetic.
\section{Random inputs and a necessary logarithm}
\begin{lemma}[Time-uniform squared averages]\label{lem:mart}
Let $M_t=\sum_{i\le t}\xi_i$ be a vector martingale with $M_0=0$ and $\nm{\xi_i}_2\le1$. With probability at least $1-\alpha$, for every $n\ge1$,
\[
 \sum_{i\le n}\nm{M_i/i}_2^2
 \le 4\sum_{i\le n}1/i+16\log(1/\alpha).
\]
\end{lemma}
\begin{proof}
Let $A_n=\nm{M_n}_2^2/n+\sum_{i<n}\nm{M_i}_2^2/(i(i+1))$ and $Z_i=\ang{M_{i-1},\xi_i}/i$. The square identity in \eqref{eq:dual} reads $A_n=2\sum_{i\le n} Z_i+\sum_{i\le n}\nm{\xi_i}_2^2/i$. For fixed $\lambda>0$,
\[
 \exp\left(\lambda\sum_{i\le n} Z_i-
 \tfrac{\lambda^2}2\sum_{i\le n}\nm{M_{i-1}}_2^2/i^2\right)
\]
is a nonnegative supermartingale starting at one by conditional Hoeffding. With probability at least $1-\alpha$ it never exceeds $1/\alpha$ by Ville's inequality \cite{howard}. The variance proxy sum is at most $A_n$. With $\lambda=1/2$ the identity implies $A_n\le2\sum_{i\le n}1/i+8\log(1/\alpha)$. The sum in the statement is at most $2A_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mc}]
Let $P$ be the input transition matrix, $\rho$ its unique invariant row. Solve simultaneously for a bounded vector-valued function $w$ on the states such that
\[
 w(s)-(P w)(s)=\mathbf e_s-\rho .
\]
Here and below identify row distributions with vectors when taking norms. The inverse of $I-P+\mathbf1\rho$ exists because a harmonic vector is constant on the unique closed class and then everywhere by absorption. This remains true for periodic chains. Applying the inverse to the centered right side gives the solution. Therefore
\[
 t(q_t-\rho)=w(s_1)-w(s_{t+1})
    +\sum_{i\le t}\big(w(s_{i+1})-(Pw)(s_i)\big).
\]
After rescaling the sum is a martingale as in Lemma~\ref{lem:mart}. The boundary is bounded and $\sum t^{-2}$ converges. Thus $\mathcal E_n(\rho)\le C_P(\log(2n)+\log(1/\alpha))$ simultaneously for all $n$ except on an event of probability at most $\alpha$. Only the input process enters the event. Apply Theorem~\ref{th:main} to every labeling and integrate the tail to obtain the expected bound.

For the converse it is enough that the reader can assign a constant mass $p$ to one outcome and $(1-p)$ times a fixed distribution to the rest, with $p$ ranging over an interval $[a,b]\subset(0,1)$ of positive length. Such readers occur already with constant lookups and a bounded linear readout with a nontrivial range. Fix the entire state path. Any learner assigns unit total mass to the possible label strings. The worst likelihood ratio is therefore at least the sum of the largest comparator likelihoods over those strings \cite{sh}. Grouping by the count of the distinguished outcome gives the lower bound
\[
 \sum_{an\le k\le bn} \binom nk (k/n)^k(1-k/n)^{n-k}.
\]
Stirling's bounds give at least $c/\sqrt n$ per term, hence log regret at least $(\log n)/2-O(1)$. Even a learner told the full state path in advance faces this lower bound.
\end{proof}

\smallhead{Implication for data order.}
The high-probability conclusion covers the same event for every possible training target on the realized states, even if an adversary sees the future states first. It says nothing about the conditional entropy of those targets. For the Markov inputs of the theorem the class of smooth history-dependent readers has the same order of excess loss as the constant subfamily. A general order theorem for one protocol need not persist if the mechanism producing the input history changes.
\section{A stationary function of the histogram is insufficient}\label{sec:sep}
A learner with a fixed number of real registers can compete with the deep class. Could one simply replace that class by a single-layer model and mix over its parameters? We now show a sharp obstruction even on inputs whose total squared frequency error stays bounded.

Use binary states and labels in $\{-1,1\}$. Put $z_t=t^{-1}\sum_{i\le t}s_i$, which determines the binary histogram. A static model uses a fixed table of functions $p(y\mid s,z_t)$ with positive probabilities and log probabilities $K$-Lipschitz in $z_t$, for fixed $K$. This includes all one-layer readers in \eqref{eq:network} under the uniform bounds. At a fixed current state their kernel average is affine in the histogram. Write $G$ for cumulative log likelihood minus that of the fair coin.

\begin{theorem}[A square-root gap]\label{th:sep}
For every $L$ divisible by eight there is an input and label sequence of length $n=4L^2$ with $\sum_t z_t^2=O(1)$ satisfying the following.
\begin{enumerate}
\item Every static model above, and every probability mixture of their sequence likelihoods, has $G\le C K$ for a numerical constant $C$.
\item A single fixed reader with two uniform heads in succession has
\[
 G=\tfrac12\log(3/2)\log(4/3)\,L+O(1).
\]
\end{enumerate}
The order $\sqrt n$ cannot be improved for the advantage over the best unrestricted state-only table on paths with $\mathcal E_n^*=O(1)$.
\end{theorem}
\begin{proof}
Set $P=L^2$. Use four epochs of $P$ rows. In epochs one, two and four repeat the state pattern $(+,-,-,+)$. In epoch three use $L$ plus signs, then repeat the pattern for $P-2L$ rows, then use $L$ minus signs. Every epoch ends with equal total counts of the two states. Outside epoch three $|z_t|\le 1/t$, and inside it $|z_t|\le (L+1)/(2P)$. This proves the energy bound.

In epoch one alternate four negative labels and four positive labels. Make epoch two entirely negative and epoch four entirely positive. In each of the three portions of epoch three, alternate negative and positive labels on the successive occurrences of each state separately. All these lists have even lengths.

Pair opposite labels with the same state. In epoch one use equal offsets in consecutive paired patterns. Across epochs two and four use equal offsets. In each portion of epoch three pair consecutive occurrences of the same state. The sum of absolute differences in $z$ over these pairs is bounded. In epoch one the paired signed counts are identical, giving differences at most $4/t^2$. In epochs two and four the differences are at most $2/P$. In epoch three paired positions are at most three apart and each single step changes $z$ by at most $2/t$ when arriving at time $t$. For equal arguments the product of opposite-label probabilities is at most $1/4$. Moving one argument therefore costs at most $K$ times its displacement in log likelihood. This proves the first assertion, including mixtures by averaging the likelihood bound.

For the deep reader use relative logit
\[
 \ell_t=\tanh\left(t^{-1}\sum_{i\le t}\tanh(z_i)\right).
\]
One uniform head averages signed state lookups and writes $\tanh(z_t)$ into an initially zero coordinate. The next averages this coordinate and writes into another fresh coordinate. Both use unit residual steps. Since $\sum_t \ell_t^2=O(1)$ by the averaging inequality, the gain is
\[
 G=\sum_t\left(y_t\ell_t/2-\log\cosh(\ell_t/2)\right)
  =\tfrac12\sum_t y_t\ell_t+O(1).
\]
In the first two epochs the partial sums of $\tanh(z_t)$ stay bounded. Within each pattern the nonzero signed counts are $+1,-1$ two positions apart, with summable differences of reciprocal times. Hence $|\ell_t|=O(1/t)$ there and adjacent increments are $O(1/t^2)$. The paired signs in epoch one and the length of epoch two give $O(1)$ total. On epoch three the adjacent increments are $O(1/P)$, again sufficient by the pairing.

In the middle portion of epoch three $z_t=(L+O(1))/t$. The two outer portions together contribute only $O(L^2/P)=O(1)$ to the sum of $\tanh(z_t)$. Replacing $\tanh(z_t)$ by $z_t$ in the middle costs $O(P(L/P)^3)$. Thus the partial sum at time $3P$ is $L\log(3/2)+O(1)$, and it remains within $O(1)$ of that value throughout epoch four. Since every label there is positive, summation and the outer $\tanh$ expansion give the claimed leading term.

Finally the statewise homogeneous logits at the minimizing $\rho$ give a static state-only table. By the first $\ell^2$ estimate in Lemma~\ref{lem:reduce} and Lipschitz readout, the sum of squared differences of a reader's logits from that table is at most $C\mathcal E_n^*$. Lipschitz log loss and Cauchy--Schwarz bound the advantage by $C\sqrt{n\mathcal E_n^*}$. All state-only tables are included in the first assertion with $K=0$.
\end{proof}

The restriction to static models concerns the likelihood of a whole sequence, including Bayesian averaging of those likelihoods. The theorem does not apply to all adaptive uses of a histogram. It separates representation by fixed probability laws from competition by a learning rule.

\begin{table}[ht]
\centering\small
\caption{Deterministic check of Theorem~\ref{th:sep}. The fourth column is the computed pairing upper bound for all $1$-Lipschitz log tables. The last column is the actual gain of the fixed two-layer reader, in nats.}\label{tab:sep}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & $n$ & $\sum z_t^2$ & Static upper bound & Two layers\\
\midrule
8 & 256 & 1.369 & 1.515 & $-.288$\\
32 & 4096 & 1.393 & 1.520 & 1.100\\
128 & 65536 & 1.398 & 1.517 & 6.697\\
512 & 1048576 & 1.400 & 1.517 & 29.093\\
1024 & 4194304 & 1.400 & 1.516 & 58.954\\
\bottomrule
\end{tabular}
\end{table}
\section{Numerical checks}
The computations ask whether the reduction can be implemented faithfully and what the extra averaging coordinate buys on small controlled examples. They do not estimate a minimax rate. We used CPUs, with independent reference calculations for the two algorithms.

\smallhead{Compression and the second proof.}
The first implementation compared \eqref{eq:compressed} with direct solves in the growing feature space on 276 predictions including 174 clipped logits, repeated inputs and unvisited states. Maximum absolute discrepancies were $6.67\cdot10^{-16}$ or less for probabilities and $5.69\cdot10^{-14}$ or less for compressed inverse entries. Both the full and reduced feature sets normalized over 256 binary continuations to within $4\cdot10^{-16}$. The second algorithm's checks covered 343 short paths, 4,601 rows and 13,579 possible next outcomes. Maximum discrepancy in the tested identities and solves was $1.34\cdot10^{-12}$. The supplement also gives a separate rational implementation of the compressed method with an inverse-matrix rounding analysis. Over 1,280 rational test predictions the probability sum on all 128 binary continuations of length seven was exactly one. These finite checks are distinct from the bit proof of Section~\ref{sec:bits}.

\smallhead{A controlled order comparison.}
We reused the 12 fixed, reader-labeled streams of \cite{pass}. Each has 32,768 predictions on three states and three labels. The generating reader uses full empirical frequencies and logits
\[
 4\tanh(\Omega q_t)+1.5\,\mathbf e_{(s_t+1)\bmod 3},
\]
with indices starting at zero and skew-symmetric $\Omega$ satisfying $\Omega_{10}=\Omega_{21}=\Omega_{02}=1$. It is realizable by one uniform attention layer. Labels are sampled from these probabilities. The four input processes use independent uniform draws, concatenated random permutations of three symbols, sorted versions of the same permutation streams, or the previous label with probability $.75$ and an independent uniform draw otherwise. The last process is controlled by labels, outside the exogenous hypothesis of Theorem~\ref{th:mc}.

\begin{table}[ht]
\centering\small
\caption{Mean cumulative loss minus the generating reader's loss, in nats over 32,768 predictions. Three seeds per row. Smaller is better. The last column counts wins of Compressed over Affine.}\label{tab:checks}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Inputs & Half-count & Block & Affine & Compressed & Wins\\
\midrule
Independent & 51.42 & 688.66 & 47.86 & 47.17 & 3/3\\
Permutations & 27.21 & 688.00 & 35.11 & 34.47 & 3/3\\
Sorted runs & 1716.13 & 443.01 & 943.41 & 944.22 & 0/3\\
Controlled & 38.12 & 688.72 & 41.31 & 40.79 & 3/3\\
\bottomrule
\end{tabular}
\end{table}

Half-count uses one frequency predictor with half a pseudocount per label for each input state. Block is the restarting two-regression method of \cite{pass}. Affine is the global Newton fit using just $(1,q_t)$ without a residual correction. Compressed uses \eqref{eq:compressed}. The two global fits share the same radius $R=3$ and curvature $\gamma=.125$. These are experimental settings. The curvature exceeds the conservative theorem bound. The generating reader is a fixed comparison, and its parameters are withheld from all learners.

The difference between the two global fits averaged less than one nat in magnitude in every regime. The much larger difference from Block also changes the restarts, features and correction. It cannot be attributed to the extra coordinate. Half-count won on permutations and controlled inputs. Sorting preserved final input frequencies but changed the generated labels. In a post hoc check about $48\%$ of the sorted rows had a generating logit relative to the last outcome outside the chosen box. Thus these data cannot isolate the causal effect of order or certify a practical advantage of the new feature. The archived protocols, per-stream scores and verification scripts permit all comparisons to be inspected.

\subsection{Stress tests with two and three layers}
We used the exact input and label construction in Theorem~\ref{th:sep} for $L=8,16,\ldots,512$. The comparison is loss minus the fixed reader's loss, not loss minus the best hindsight loss. We also drew 16 independent label streams at each length from the same reader's probabilities. All fits use the previous experimental settings, with Betting using the affine base and the factor in \eqref{eq:self}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=.57cm,font=\small]
\draw (0,1)--(0,-5)--(6,-5);
\foreach \j in {0,...,6}{\node[below] at (\j,-5) {$2^{\the\numexpr8+2*\j\relax}$};}
\foreach \j in {-5,...,1}{\draw[gray!25] (0,\j)--(6,\j);\node[left] at (0,\j) {\j};}
\node[above] at (3,1) {Loss difference in units of $10^4$ nats};
\draw[thick,graytext] (0,.0005)--(1,.0007)--(2,.0009)--(3,.0012)--(4,.0018)--(5,.0026)--(6,.0043);
\draw[thick,clay] (0,-.0004)--(1,-.0031)--(2,-.0151)--(3,-.0642)--(4,-.2614)--(5,-1.052)--(6,-4.2168);
\draw[thick,navy] (0,-.0005)--(1,-.0037)--(2,-.0174)--(3,-.0734)--(4,-.2985)--(5,-1.2005)--(6,-4.8110);
\draw[thick,pine,dashed] (0,-.0004)--(1,-.0032)--(2,-.0154)--(3,-.0652)--(4,-.2657)--(5,-1.0693)--(6,-4.2860);
\node[graytext] at (.6,-6.1) {Half-count};
\node[clay] at (2.2,-6.1) {Affine};
\node[navy] at (3.8,-6.1) {Compressed};
\node[pine] at (5.4,-6.1) {Betting};
\end{tikzpicture}
\caption{Deterministic labels from the separation construction. The adaptive fits exploit long runs of identical labels. Their negative differences do not contradict the static likelihood bound.}
\end{figure}

For the random readers use a stationary symmetric binary Markov chain with flip probability $.15$. Begin with $z_t=s_t\in\{-1,1\}$ and preserve the state as a separate lookup. At each layer the query is $s_t$, the key and value are the current scalar $z_i$, and scores are $a s_t z_i$. Add $.5\tanh(b+cH_t)$ with $H_t$ the normalized attention average. Draw $a,c$ uniformly on $[-1,1]$ and $b$ on $[-.5,.5]$ independently at each layer. The final scalar is the logit. Use 64 seeds at each depth and 32,768 predictions per seed.

\begin{center}
\small
\begin{tabular}{lrrrr}
\toprule
Labels & Half-count & Affine & Compressed & Betting\\
\midrule
Witness, stochastic, $2^{20}$ & 12.94 & 15.50 & 16.00 & 15.64\\
Random reader, depth two & 9.49 & 9.89 & 10.07 & 9.95\\
Random reader, depth three & 10.06 & 10.28 & 10.47 & 10.35\\
\bottomrule
\end{tabular}
\end{center}
For the random readers, paired mean differences of Compressed minus Affine were $.183$ and $.189$ nats with standard errors $.022$ and $.025$. Betting minus Affine gave $.063$ and $.064$ with standard errors $.004$ and $.004$. Neither extra mechanism improved the mean on these draws. The comparison is descriptive for the specified parameter distribution.

\section{Scope and relationship to earlier results}
\begin{center}
\small
\begin{tabular}{p{.25\linewidth}p{.3\linewidth}p{.34\linewidth}}
\toprule
Setting & Inputs & Comparison\\
\midrule
Here & Arbitrary states and labels & $O(\log(2n)+\mathcal E_n^*)$ with fixed real registers\\
Companion \cite{pass} & Autoregressive words & Restarted fits and cubic logarithmic regret\\
Dynamic regret \cite{jac} & Time-indexed competitors & Reduction to kernelized static regret\\
Conditional laws \cite{wu} & Restricted input laws & Learning under distributional constraints\\
\bottomrule
\end{tabular}
\end{center}
The comparator depends on the entire state history. Existing regret results for classes of mappings on the current covariate under a limited number of conditional input laws \cite{wu} intersect our setting in their treatment of exogenous processes. Supplying the whole history as the current covariate can destroy that limited-law hypothesis. The conditional-error problem here is also different from establishing convergence of a sequence generated by a fixed network \cite{blumer}. The labels need not be generated by any reader.

The methods in Sections~\ref{sec:kernel} and \ref{sec:bet} draw on classical online second-order algorithms, regularized dynamic comparisons, and forecasting games. The time kernel, the determinant comparison, the projection and the vector bet are not priority claims. The key result is the uniform representation in Lemma~\ref{lem:reduce}, with two different norms on the remainder terms, and its consequences for sequential learning. A global squared discrepancy alone does not constrain every dynamic comparator. Here the use of averaging in the network is what makes that discrepancy sufficient.

The conclusions require a fixed finite state space and bounded regularity. The compressed inverse already requires order $d^3$ real numbers across all states. Constant cost refers to growth in sequence length. The fixed constants can be large. The theorem does not imply that a learner can reconstruct the chosen network or match every individual forecast. Determining which position mechanisms and which nonsmooth query maps admit a reduction of comparable strength remains open.

\end{document}